\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\title[The cyclotomic defect and standard relations]{The cyclotomic defect and\\standard relations in weight two}
\author{Jiaming Zhang}
\date{}
\hypersetup{pdftitle={The cyclotomic defect and standard relations in weight two},pdfauthor={Jiaming Zhang}}
\begin{document}
\begin{abstract}
We compute the dimension of the cokernel of the cyclotomic cut in weight two at all prime powers and at all levels divisible by two or three. In the second range the answer depends only on the distinct prime divisors of the level. It proves the conjectures of Hirose and Sato on these levels. At powers of primes \(p\ge5\), a weighted finite difference argument gives independence of the primitive triangle vectors modulo \(p\). We also determine the dimension of the quotient by the standard relations at every level \(N\ge3\). Together these formulas prove Zhao's Conjecture 8.7(a) and give a uniform formula at cubes that accounts for Hirose's computation at level \(343\). Under the fixed line criterion and the comparison of realizations specified in the final section, we give a basis of the complex values at every level \(N\ge3\) and compute the rank contributed by any family of double values. Under the same hypotheses we prove that at every level \(N=p^a\) with \(p\ge5\) prime and \(a\ge1\), the standard relations in weight two are complete and the corresponding upper bound is attained. The case \(a=2\) gives Zhao's Conjecture 8.7(b).
\end{abstract}
\maketitle
\section{The defect and its dual}
In his study of multiple polylogarithm values at roots of unity, Zhao \cite[\S8]{Z} compared the dimension left by the standard relations with a bound arising from the motivic fundamental group. His computations led to conjectural formulas at the square and the cube of a prime. A central quantity in these formulas is the dimension \(k(N)\) of the kernel of the Ihara bracket on the weight-one image at level \(N\).

Hirose \cite[\S6]{H} studied the cokernel of the iterated cut in weight and depth two. Its dimension \(\kappa(N)\) vanishes precisely when the spanning condition \(P(N,2,2)\) of \cite[Definition 9 and Proposition 21]{H} holds. For powers of two or three, his spanning theorem \cite[Theorem 6]{H} applies in all weights. For weight two he asked whether vanishing persists at products of these powers. For levels \(2p\) and \(3p\) with \(p\ge5\) prime, Nobuo Sato proposed a formula in terms of a subgroup index.

The two dimension problems are dual. We give the identification in \S1.4 and compute the common dimension in the following ranges. For each prime \(p\mid N\) set
\[
 I_p(N)=[\mathbb F_p^\times:\langle-1,\ell\bmod p\mid
              \ell\mid N,\ \ell\ne p,\ \ell\ {\rm prime}\rangle],
 \qquad b(N)=\sum_{p\mid N}(I_p(N)-1).
\]
\begin{theorem}\label{thm:defect}
For \(N\ge3\) the bracket kernel is dual to the cokernel of the cut. In particular \(k(N)=\kappa(N)\). At every level \(N\ge1\) one has \(\kappa(N)\ge b(N)\), with the following exact formulas.
\[
 \kappa(N)=
 \begin{cases}
 b(N), & 2\mid N\ \text{or}\ 3\mid N,\\[2pt]
 \displaystyle\frac{(p-1)p^{a-1}\big((p-5)p^{a-1}+6\big)}{24},
 &N=p^a,\ p\ge5\ \text{prime},\ a\ge1 .
 \end{cases}
\]
At arbitrary level \(b(N)\) is the dimension of the subspace of the dual kernel whose restrictions to all divisor levels are boundary symbols, as defined in \S3.
\end{theorem}
\begin{corollary}\label{cor:hs}
For \(a,b\ge0\) we have \(\kappa(2^a3^b)=0\). If \(q\in\{2,3\}\), \(p\ge5\) is prime and \(a,b\ge1\), then
\[
              \kappa(q^a p^b)=[\mathbb F_p^\times:\langle-1,q\rangle]-1.
\]
\end{corollary}
\begin{proof}
The unit groups modulo two and three are generated by the sign. Thus only \(p\) can contribute to the second formula. At level one the weight-one space is zero.
\end{proof}
The first assertion proves Hirose's conjecture \cite[Conjecture 48]{H}. The second, with \(a=b=1\), proves Sato's conjecture \cite[Conjecture 49]{H}. For distinct primes \(p,q\), Hirose \cite[Theorem 50]{H} proved the lower bound \(\kappa(qp)\ge I_p(qp)-1\). For \(p\ge5\) the case \(a=1\) of the prime-power formula recovers the result of Goncharov recalled in \cite[\S6]{H}.

\subsection{Standard relations}
Let \(d(2,N)\) be the dimension over \(\mathbb Q\) of the span of the convergent multiple polylogarithm values of weight two at \(N\)-th roots of unity. Write \(\mathrm{SR}(N)\) for the dimension of the formal quotient by the standard relations of \cite[Definition 5.1]{Z}, and \(\mathrm{sr}(N)\) for its dimension modulo products. Evaluation gives \(d(2,N)\le\mathrm{SR}(N)\). For \(N\ge3\) put
\[
 h=\varphi(N)/2,\quad \nu=\omega(N),\quad s=h+\nu,\qquad
 J_2(N)=N^2\prod_{p\mid N}(1-p^{-2}),
\]
where \(\omega(N)\) counts distinct primes. Set \(t(3)=0\) and \(t(N)=(J_2(N)-6\varphi(N))/12\) for \(N\ge4\).
\begin{theorem}\label{thm:standard}
For every \(N\ge3\),
\[
 \mathrm{sr}(N)=h+t(N),\qquad
 \mathrm{SR}(N)=\binom{s+1}{2}+h+t(N).
\]
The space of scalar solutions of the standard relations vanishing on products and dilogarithms contains a natural copy of the image of the bracket. Its codimension is
\[
 \delta(N)=t(N)-\binom{s-1}{2}+\kappa(N).
\]
In particular \(\delta(p^a)=0\) for every prime \(p\ge5\) and \(a\ge1\).
\end{theorem}
\begin{corollary}\label{cor:zhao}
For \(p\ge5\) prime we have
\begin{align*}
 k(p^2)&=p(p-1)(p-2)(p-3)/24,\\
 \mathrm{SR}(p^2)&=(5p^4-6p^3+19p^2-18p+24)/24,\\
 k(p^3)&=p^2(p-1)((p-5)p^2+6)/24,\\
 \mathrm{SR}(p^3)&=(5p^6-6p^5+p^4+18p^3-18p^2+24)/24 .
\end{align*}
\end{corollary}
The first two equalities prove Zhao's Conjecture 8.7(a) \cite[p.~29]{Z}. For cubes, Hirose \cite[\S6.1 and Table 1]{H} observed that the value at \(p=7\) called for a different formula. The last two equalities give the kernel dimension and the standard bound for every \(p\ge5\). We compare them with Conjecture 8.8(a) in \S\ref{sec:compare}. Using the two external results specified in \S\ref{sec:numerical}, the bounds at squares and the corrected bounds at cubes are attained by the complex values. In the other direction, Corollary~\ref{cor:excess} gives a positive lower bound on the number of independent non-standard relations for a family of composite levels.

\subsection{Outline}
The common dual system has two descriptions. On primitive rows it gives a modular symbol. On zero-sum triples it tests linear relations among exterior products of weight-one letters. In \S\S2--4 the lines in a square of lifts at two or three force a Hecke relation modulo boundary symbols. We classify the surviving boundary symbols in \S\S5--6. At prime powers with \(p\ge5\) the triangle description gives a different argument. In \S7 a difference in the nonunit coordinate lowers a filtration by exactly one, while every correction lowers it by at least two. We compute the formal dimension in \S8 and identify the triangle map inside the homogeneous part in \S9. In \S\ref{sec:numerical} the cut selects a spanning family of complex values. Under the fixed line criterion of \cite[Corollary 7.2]{Mon} and the comparison of \cite[Lemma 3.1 and Appendix A]{Odd}, commutators separate the double values, and translations separate the remaining products and dilogarithms.

\subsection{The dual system}

All maps are defined over \(\mathbb Q\). In the modular symbol calculation we extend scalars to \(\mathbb C\), which preserves ranks. Let \(\mathcal K_N\) consist of functions \(F:(\mathbb Z/N)^2\to\mathbb C\) even in each argument, zero on the axes, with
\begin{align*}
 F(c,d)&=-F(d,c),\\
 F(c,d)&=F(c,c+d)+F(c+d,d),                                    \tag{1}\\
 F(rc,d)&=\sum_{i\bmod r} F(c+iN/r,d)
            &&(r\mid N\text{ prime},\ rc\ne0\bmod N).          \tag{2}
 \end{align*}
To specify the map explicitly, let \(Y\) be the rational vector space with generators \(e_x\), \(x\in\mathbb Z/N\), subject to \(e_0=0\), \(e_{-x}=e_x\) and
\[
 e_{rx}=\sum_{i\bmod r} e_{x+iN/r}\qquad(r\mid N\text{ prime},\ rx\ne0\bmod N).
\]
The cut \(D_N\) from the free space on ordered pairs to \(Y\otimes Y\) has columns
\[
D_N(u,v)=e_{u-v}\otimes e_v-e_{v-u}\otimes e_u+e_v\otimes e_u
\qquad(u,v\in\mathbb Z/N).
\]
Distribution in the second variable of the dual system follows by alternation. Then \(\dim\mathcal K_N=\kappa(N)\). Indeed the weight-one dual in \cite[Definition 20]{H} is precisely evenness, zero at zero and distribution off zero. Composite distributions follow by taking successive roots. In the \(ab\)-distribution, \(ab\mid N\), every \(a\)-th root of \(abx\ne0\) is a nonzero multiple of \(b\), and taking its \(b\)-th roots counts each required lift once. On the two factors the transpose of \cite[(6.1)]{H} imposes
\[
           F(u-v,v)-F(v-u,u)+F(v,u)=0.
\]
Adding the transposed equation gives alternation. Substituting \(u=c+d,v=d\) now gives (1), reversibly. This derivation fixes the summation length in (2) directly from Definition 20.

For every \(m\mid N\) the restriction \(F_m\in\mathcal K_m\) is given by
\[
                 F_m(x,y)=F((N/m)x,(N/m)y).       \tag{3}
\]
Each lift in (2) at level \(m\) becomes exactly a lift at level \(N\). A pair at level \(m\) is called primitive when \(\gcd(c,d,m)=1\), with no requirement that the two entries separately be units. Every pair at level \(N\) comes by scaling such a pair at a divisor.

\subsection{The bracket in the image Lie algebra}
Suppose \(N\ge3\) and fix a primitive root \(\xi\) of order \(N\). Following Zhao \cite[p.~21]{Z}, give the image \(\mathfrak g\) of the motivic Lie algebra acting on the cyclotomic fundamental group the induced depth filtration. Denote its graded pieces in weight \(w\) and depth \(d\) by \(\mathfrak g_{-w,-d}\). For the Ihara bracket
\[
 \beta_N:\bigwedge^2\mathfrak g_{-1,-1}\longrightarrow\mathfrak g_{-2,-2}
\]
we claim that \(\ker\beta_N\simeq(\operatorname{coker}D_N)^\vee\) over \(\mathbb Q\).
Write \(K=\mathbb Q(\mu_N)\) and let \(\Gamma_N\subset K^\times\otimes_{\mathbb Z}\mathbb Q\) be the span of the classes of \(1-\zeta\) for \(\zeta\in\mu_N\setminus\{1\}\). By \cite[\S5.1, Proposition 5.11]{DG}, the action on the cyclotomic path torsors factors through the group of \(\operatorname{MT}(K)_{\Gamma_N}\). In weight one we therefore use \(\Gamma_N\), which can be smaller than the full space of \(S\)-units tensored with \(\mathbb Q\), where \(S\) consists of the places above \(N\). The description of the image in \cite[Theorem 6.8(ii), Remark 6.9(ii)]{DG} identifies \(\mathfrak g_{-1,-1}\) with \(Y^\vee\) by evenness and distribution at nonzero targets, in agreement with \cite[Theorem 19]{H}.

 A vector \(a\) has coefficients \(a_x=a(e_x)\) at the Lie generators \(E_x\) corresponding to \(\xi^x\). In this notation \(E_0\) is the generator at \(1\), distinct from the generator at the puncture \(0\). For \(a,b\) write
\[
 F(u,v)=a_u b_v-b_u a_v .
\]
With \(\tau_v E_x=E_{x+v}\), the formulas in \cite[(5.13.4), (5.13.6)]{DG} give
\[
 \partial_a E_v=[-\tau_v a,E_v],\qquad
 \{a,b\}=[a,b]+\partial_a b-\partial_b a .
\]
The coefficient of \(E_u E_v\) in this expression is
\[
 F(u,v)-F(u-v,v)+F(v-u,u)=-F(D_N(u,v)).
\]
The ordered-word coefficients detect the bracket in the ambient free Lie algebra. They also detect its class in the depth-graded image, since weight two has no depth-three component. The formula extends linearly to the whole exterior square. Conversely,
\(D_N(u,v)+D_N(v,u)=e_u\otimes e_v+e_v\otimes e_u\),
so every functional annihilating the image is alternating. This proves the assertion. 
In particular the equality of the two defects is independent of the numerical dimension assumption preceding \cite[(38)]{Z}.

\section{The distribution calculation, including the axes}

Let \(q\in\{2,3\}\), \(n=qL\), \(F\in\mathcal K_n\). Let \(R=\{1\}\) if \(q=2\), and \(R=\{1,-1\}\) if \(q=3\). Write
\[
 \begin{split}
 \mathcal T F(c,d)={}& F(qc,d)+F(c,qd)\\
  &+\sum_{r\in R}\big(F(qc,d-rc)+F(c-rd,qd)\big),\\
 E(y)={}&\sum_{i\bmod q}F(iL,y),\qquad b_q(y)=E(qy)-qE(y).
 \end{split}
\]
Here \(\mathcal T\) is a formula on \emph{all} pairs. We claim the following identity at level \(n\).
\[
 \mathcal T F(c,d)=qF(c,d)+F(qc,qd)
     +{\bf1}_{c=0}b_q(d)-{\bf1}_{d=0}b_q(c).                   \tag{4}
\]

To prove it put \(c_i=c+iL,\ d_j=d+jL,\ \rho={\bf1}_{qc=0},\ \sigma={\bf1}_{qd=0}\). Without the exceptional terms, the two initial terms in \(\mathcal T\) give the horizontal and vertical lines in the \(q\)-by-\(q\) array \(F(c_i,d_j)\). The exceptional terms are \(-\rho E(d)+\sigma E(c)\), by the definition of \(E\). For \(r\in R\), (1) and evenness give
\[
 F(c_i,d-rc)+F(c-rd,d_{ri})=F(c_i,d_{ri}).
\]
For \(r=1\) split using the difference \(d_{i}-c_i\). For \(r=-1\) use the sum \(d_{-i}+c_i\). Thus the other lines are the slopes \(r\), with corrections \(-\rho E(d-rc)+\sigma E(c-rd)\). This is the use of \(q\le3\). The lines cover every entry once and the center \(q\) extra times.

Summing the entire array by (2) with the exceptions retained gives
\[
 \sum_{i,j}F(c_i,d_j)=F(qc,qd)+\rho E(qd)-\sigma E(qc).
\]
In fact \(\sum_j E(y+jL)=E(qy)\) even when \(qy=0\), because then the sum is that of a skew array on the \(q\)-torsion subgroup. If \(qc=0\) with \(c\ne0\), the \(q\) arguments \(d-rc\) for \(r=0\) and \(r\in R\) run through all \(d_j\). Their contribution cancels \(\rho E(qd)\). At \(c=0\) it leaves exactly \(b_q(d)\). The second axis follows by alternation. This proves (4) without extending (2) to zero.

\section{Periods of modular symbols}

We give the details that fix the normalization of the operators. At level \(m\), a function \(B\) on primitive pairs satisfying the symmetries and (1) gives a \(\Gamma=\Gamma_1(m)\)-invariant additive symbol by
\[
       \phi(g0\longrightarrow g\infty)=B(c,d),\qquad
       g=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in SL_2(\mathbb Z).
\]
Indeed primitive bottom rows modulo \(m\) classify the orbits under left multiplication by \(\Gamma\). Reversing a Farey edge gives \((d,-c)\), and splitting at the mediant gives \((c,c+d),(c+d,d)\). These generate the relations by the Manin presentation, see \cite[\S\S8.1--8.2]{S}. Equivalently sum along a path of Farey edges. Closed finite paths are sums of oriented triangle boundaries by the Farey tessellation. This defines \(\phi\) on every ordered pair of rational cusps.

The homomorphism \(\gamma\mapsto\phi(s\to\gamma s)\) is independent of \(s\) and kills parabolics, since each fixes a cusp. It gives a class on the compact modular curve \(X_1(m)\). Indeed filling the cusps kills the parabolic loops, and finite stabilizers are killed automatically in characteristic zero. Conversely, any class on the compact curve has a period homomorphism \(\lambda\) vanishing on parabolic and finite stabilizers. Choose one base cusp \(s_i\) per orbit and put \(h(\gamma s_i)=\lambda(\gamma)\). This is well defined, and the differences of \(h\) give an invariant additive symbol with periods \(\lambda\), without a parity restriction. The kernel of the period map on symbols consists exactly of
\[
                   \phi(s\to t)=h(t)-h(s)                       \tag{5}
\]
with \(h\) a function on the cusps modulo \(\Gamma\), as follows on taking \(h(t)=\phi(s_0\to t)\). We call these the boundary symbols. In particular an even function \(b\) on the units defines the boundary symbol
\[
               {\bf1}_{c=0}b(d)-{\bf1}_{d=0}b(c).
\]
Take \(h(a/c)={\bf1}_{c=0\bmod m} b(a^{-1}\bmod m)\), evaluated only when the indicator is one. We can discard levels \(m\le4\) directly for \(\mathcal K_m\). At level four, for example, only \(F(2,1)\) can be nonzero up to symmetry, and (2) gives \(F(2,1)=F(1,1)+F(3,1)=0\).

For a unit \(u\bmod m\) write \(D_u\) for the action of a matrix in \(\Gamma_0(m)\) of lower-right entry \(u\bmod m\) on both endpoints of the symbol. This multiplies its bottom row by \(u\). On the compact cohomology it is unitary for the Hodge inner product and has finite order. Put
\[
 \alpha_j=\begin{pmatrix}1&j\\0&q\end{pmatrix},\quad
 j\bmod q,\qquad \beta=\operatorname{diag}(q,1).
\]
When \(q\mid m\), the sum of the actions of the \(\alpha_j\) on the two endpoints is denoted by \(U_q\). When \(q\nmid m\), add the action of \(\delta_q\beta\), with \(\delta_q\) a representative of \(D_q\), to obtain \(T_q\). There is no weight normalization in these definitions.

To check the cosets, consider the determinant-\(q\) integral matrices congruent modulo \(m\) to \(\left(\begin{smallmatrix}1&*\\0&q\end{smallmatrix}\right)\). A matrix with first column primitive and second column \(j\) times the first modulo \(q\) lies in \(\Gamma\alpha_j\) by subtracting the multiple and dividing the second column by \(q\). Here one must check the new bottom-right entry even for \(q\mid m\). It is 1 modulo \(m\) by the determinant-one condition and first column. If the first column is divisible by \(q\), necessarily \(q\nmid m\), and dividing it by \(q\) gives the coset of \(\delta_q\). Right multiplication by \(\Gamma\) permutes these orbits under left multiplication. They form one double coset since the translations permute the \(j\)'s transitively and, in the good case, \(\Gamma\) surjects onto \(SL_2(\mathbb F_q)\) and acts transitively on the kernel lines. The same description gives commutation of \(T_q\) with \(D_u\) by conjugation. Both operators commute with reflection \(z\mapsto-\bar z\). For the upper triangular terms this interchanges the residues \(j,-j\).

We need just two exclusions on compact cohomology:
\[
                 \ker(U_q-q)=0,\qquad
                 \ker(T_q-q-D_q)=0,                            \tag{6}
\]
each at its indicated level. Here is a proof to avoid using a bound with a different Hecke normalization.

For an operator with \(r\) orbits for the left action of \(\Gamma\), take a common torsion-free finite-index subgroup \(\Gamma'\) of \(\Gamma\) with \(A\Gamma' A^{-1}\subset\Gamma\) for every displayed representative \(A\). On \(X_{\Gamma'}\) the pullback of the image class is the sum of the \(r\) pullbacks via \(z\mapsto Az\). This follows by evaluating the symbol on paths from \(s\) to \(\gamma s\) for \(\gamma\in\Gamma'\). Each map, including \(z\mapsto z\), has the same degree by invariance of hyperbolic covolume under conjugation. The Hodge norm of a pulled-back class is multiplied by the square root of that degree, by change of variables on harmonic differentials. See \cite[Theorem 9.12]{M} for harmonic representatives. If the eigenvalue were \(r\), equality in the triangle inequality forces all pullbacks to equal the pullback via the identity. In particular a holomorphic component \(f(z)\,dz\) would satisfy \(f(z/q)/q=f(z)\). Its cusp expansion at infinity has no constant term and comparison of the first nonzero term is impossible. The antiholomorphic component vanishes in the same way. This proves the first exclusion and excludes \(q+1\) in the second.

In the good case \(T_q^*=D_q^{-1}T_q\). For clarity, for a double coset \(\Gamma A\Gamma\) the correspondence projects \(X_{\Gamma\cap A^{-1}\Gamma A}\) to \(X_\Gamma\) by the identity and by \(A\). Pullback along the second projection followed by trace along the first gives precisely the sum over the indicated orbits of the left action, by decomposing a fiber into sheets. Integration identifies the adjoint with the correspondence with the projections interchanged, represented by \(\operatorname{adj}(A)\). This test ignores only the finite set of branch points. Adjugation replaces the residue condition by \(\left(\begin{smallmatrix}q&*\\0&1\end{smallmatrix}\right)\), and left multiplication by \(\delta_q\) takes that set bijectively back to the original one. Now decompose into \(D_q\)-eigenspaces with eigenvalue \(s\), \(|s|=1\). An eigenvector with \(T_q\)-eigenvalue \(q+s\) would have
\[
                      q+s=\overline{s^{-1}(q+s)}=qs+1
\]
by pairing it with itself. Thus \(s=1\), which is already excluded. This proves (6).

\section{From the array to compact cohomology}

Fix \(q\in\{2,3\}\) dividing \(N\). We show that the primitive symbol of \(F_m\) is boundary for every \(m\mid N\).

First let \(q\nmid m\). On primitive rows modulo \(m\), the action of \(T_q\) is the formula \(\mathcal T\) in \S2. Indeed multiply the matrix \(g\) representing the row on the left by each coset representative. The resulting matrices have bottom row \(q(c,d)\bmod m\) and their kernel lines modulo \(q\) run over all lines. The one with first column divisible by \(q\) gives a unimodular matrix of bottom row \((c,qd)\) after dividing that column by \(q\), with unchanged endpoints. All the others decompose as
\[
                    g'\begin{pmatrix}1&r\\0&q\end{pmatrix},
                 \qquad g'\text{ of bottom row }(qc,d-rc).
\]
Here \(r=0\) or \(r\in R\). The path is \(g'(r/q\to\infty)\). Go via \(g'0\) when \(r\ne0\). The extra edge comes from \(g'\left(\begin{smallmatrix}0&r\\-r&q\end{smallmatrix}\right)\), whose bottom row is \((c-rd,qd)\). All these matrices give primitive rows. This gives the operator with the stated orientation.

Apply (4) at level \(qm\), to \(F_{qm}\) at \((qc,qd)\). After restriction every term on the left is one of the terms of \(T_q F_m\), since all entries are scaled by \(q\). Thus
\[
                        (T_q-q-D_q) F_m
\]
on primitive rows is a boundary symbol, the axis term of (4) with function \(d\mapsto b_q(qd)\) on units of level \(m\). By (6), \(F_m\) is boundary there.

Next let \(q\mid m\), \(L=m/q\). Induct on the exponent of \(q\) in \(m\) and write \(A=F_L\). For a primitive row with \(q\mid c\), necessarily \(q\nmid d\). In the preceding calculation for \(U_q\) the first column cannot be divisible by \(q\), since \(a\) is a unit modulo \(q\) and \(c=0\bmod q\). The slopes run over all residues, since \((b+jd)/a\bmod q\) does. Hence \(U_q\) on these rows gives \(\mathcal T\) with just \(F_m(c,qd)\) omitted. Division of a bottom-row entry by \(q\) in this argument uses actual integers. For example the matrix \(\alpha_j g\) has exact bottom row \((qc,qd)\), so the bottom row of \(g'\) is \((qc,d-rc)\) even at bad level. Identity (4) gives
\[
 (U_q-q) F_m(c,d)
   =A(c,d)-A(c/q,d)+{\bf1}_{c=0\bmod m} b_q(d).              \tag{7}
\]
The function \(b_q\) in (7) is taken at level \(m\). The first term is restriction of the symbol of \(A\) along the identity map from level \(m\) to level \(L\). The second is its pullback by \(z\mapsto qz\), since \(\beta g\) divided by \(q\) in its first column is unimodular with row \((c/q,d)\). This map is defined on modular curves because \(\beta\Gamma_1(m)\beta^{-1}\subset\Gamma_1(L)\). The last term is the restriction of the axis boundary in \S3.

All three terms on the right extend in this way to boundary symbols on the whole primitive set by induction. They and the left side are reflection-even. Such symbols are determined by the rows with \(q\mid c\). In fact one can swap the entries, and when neither is divisible by \(q\) one can change a sign to make their sum divisible by \(q\), then use (1). Consequently the identity of symbols holds globally with the two stated pullbacks and the axis boundary. The exclusion needed here is \(\ker(U_q-q)=0\) from (6). The class of \(F_m\) therefore vanishes. This completes the induction.

\section{Classification of the boundary part}

In this section \(m\) is arbitrary. Suppose that \(F_m\) is a boundary on primitive pairs. A cusp with coprime column \((a,c)\) is determined for \(\Gamma_1(m)\) by \(c\bmod m\) and \(a\bmod \gcd(c,m)\), up to simultaneous sign. To see sufficiency, an upper unipotent matrix modulo \(m\) adjusts \(a\) by any multiple of \(c\). Two unimodular completions of the same first column modulo \(m\) differ on the right by such a matrix, which lifts to an integral translation fixing infinity. The residual left factor is in the principal congruence subgroup.

We may average the cusp function in (5) with its reflection \(a/c\mapsto-a/c\), since \(F_m(-c,d)=F_m(c,d)\). In a matrix with bottom row \((c,d)\) one has \(a\equiv d^{-1}\bmod \gcd(c,m)\) and \(b\equiv -c^{-1}\bmod\gcd(d,m)\). Thus on primitive rows we can write
\[
                F_m(c,d)=C(c,d)-C(d,c),                        \tag{8}
\]
where \(C(c,d)\) depends on \(c\bmod m\) and \(d\bmod\gcd(c,m)\), even in both variables. Denote its value when \(c\) is a unit by \(f(c)\).

\subsection{Mixed levels}

Suppose at least two primes divide \(m\). Then \(f\) is constant. For a prime \(r\) with \(r^2\mid m\), distribution in the first entry at \((r,d)\), with \(d\) a unit, yields
\[
       C(r,d)=\sum_{i\bmod r}f(1+i m/r)-(r-1)f(d).
\]
Thus \(f\) factors through reduction modulo \(r\). Two such primes suffice by the Chinese remainder theorem. If instead \(r\) divides \(m\) exactly once, put \(m=rL,\ L>1\), and let \(c\) have residues \(0\bmod r,\ x\bmod L\) with \(x\) a unit. Of its \(r\) preimages under multiplication by \(r\), one has residues \((0,r^{-1}x)\), say \(c'\), and the others are units. Hence
\[
 C(c,d)-C(c',d)=\sum_{r z=c,\ z\ {\rm unit}}f(z)-(r-1)f(d).
\]
Sum around an orbit of \(x\mapsto r^{-1}x\) to see that \(f(d)\) is independent of the unit \(d\).

Subtract this constant from \(C\), so that \(f=0\). If \(g=\gcd(d,m)>1\) misses a prime \(r\mid m\), let \(t\) be any unit modulo \(g\). Choose \(c\equiv0\bmod r,\ c\equiv t\bmod g\). Then \(c\ne0\bmod m\) and \((c,d)\) is primitive. Choose a unit \(d'\bmod m\) agreeing with \(d\bmod\gcd(c,m)\). For each \(z\) with \(rz=c\), \(\gcd(z,m)\mid\gcd(c,m)\), and \(z\equiv r^{-1}t\bmod g\). Subtract the first-variable distributions for \((c,d)\) and \((c,d')\). Formula (8) cancels the terms \(C(c,\cdot)\) and all \(C(z,\cdot)\), leaving
\[
                         C(d,t)=r C(d,r^{-1}t).
\]
Here the second argument denotes its class modulo \(g\). Iteration around the finite orbit gives zero.

If \(d\ne0\) contains every prime of \(m\), choose \(r\) with \(0<v_r(d)<v_r(m)\). Lift \(d\) repeatedly under multiplication by \(r\), using a unit in the other position. Each lift lowers the valuation by one, until \(r\) is absent, and hence \(F_m(d,c)=0\) for all units \(c\). Every unit class modulo \(g\) extends to such a \(c\), so \(C(d,\cdot)=0\) as well. At \(d=0\) use the axes. We conclude
\[
       F_m(c,d)=0 \quad\text{on all primitive pairs at a mixed level}.       \tag{9}
\]

\subsection{A single prime power}

Suppose \(m=p^a,\ a\ge1\). Then \(f\) factors modulo \(p\), by the first calculation of \S5.1 if \(a\ge2\). For \(c,d\ne0\) let \(v=v_p(c), w=v_p(d)\), both less than \(a\). Expanding both entries by distribution all the way back to units gives
\[
            F_m(c,d)=p^{v+w}
          \big(f(c/p^v\bmod p)-f(d/p^w\bmod p)\big).           \tag{10}
\]
Each unit lift has the indicated residue and their numbers are \(p^v,p^w\). Conversely (10), extended by zero at the axes, works for any even \(f\) on \(\mathbb F_p^\times\). Distribution follows by counting lifts. For (1), when \(v<w\) the leading unit of \(c+d\) is that of \(c\), and the first term vanishes. The case \(v>w\) is symmetric. For \(v=w\), put \(u=c/p^v\) and \(u'=d/p^v\). If \(u+u'\not\equiv0\pmod p\), the two differences telescope. Otherwise \(f(u)=f(u')\) by evenness, and the two terms on the right cancel or both vanish. The axes give the identity immediately.

This is indeed boundary on primitive pairs. Take \(C(c,d)=f(c)\) at units, \(C(0,d)=f(d)\), and otherwise
\[
                 C(c,d)=p^v f(c/p^v)+(1-p^v) f(d)
\]
when \(0<v<a\) and \(d\) is a unit. Each \(f\) is read modulo \(p\). These functions have exactly the indicated cusp dependence. Restricting to a lower power \(p^j\) merely multiplies (10) at that level by \(p^{2(a-j)}\).

\section{Reassembling all levels}

For \(p^a\Vert N\) put \(D=N/p^a\). On a pair with both entries multiples of \(D\), use (10) after dividing them by \(D\), and extend by zero elsewhere. Apart from the axes, the supports for different primes are disjoint. If every divisor symbol is boundary, (3) and (9) prove that the sum of these functions recovers the whole kernel element. Indeed a primitive pair at a mixed divisor contributes zero, and a pure divisor is a restriction of its maximal power.

For each prime \(\ell\mid N\) distinct from \(p\), distribution in the first argument, with second argument \(D y\ne0\) and target \(D x\ne0\), has exactly one lift divisible by \(D\), namely \(D(\ell^{-1}x\bmod p^a)\). For units \(x,y\), the second coordinate stays fixed, so \(f(x)-f(y)=f(\ell^{-1}x)-f(y)\). Thus
\[
                              f(\ell t)=f(t).
\]
Conversely these invariances suffice. A target not in the support cannot acquire a lift in it. For multiplication by \(p\), a target in the support has all its lifts there since \(p\) is prime to \(D\), so distribution reduces to the one at \(p^a\). The Manin relation is preserved because two of \(c,d,c+d\) divisible by \(D\) imply divisibility of the third. A mixed restriction has zero primitive symbol, while a pure restriction is as in \S5.2. Constants in \(f\) give exactly the zero function for each prime. This proves the boundary dimension \(b(N)\) for all \(N\) and the lower bound. Combining with \S4 proves the small-prime assertion of Theorem~\ref{thm:defect}.

\subsection{Examples and limits}
For \(N=410=2\cdot5\cdot41\), the factor at 5 contributes zero.
Modulo 41 both 2 and 5 are squares, and 2 has order 20. Thus
\(\kappa(410)=1\). In particular three distinct prime factors do not force surjectivity.
For \(N=55\) one has \(b(55)=1\), whereas \cite[Table 1]{H} gives \(\kappa(55)=2\). The boundary subspace can therefore be proper when the level is prime to six.

\section{Primitive triangles at prime powers}
Let \(N=p^a\) with \(p\ge5\) prime and \(a\ge1\). Put \(L=p^{a-1}\), \(f=N-L=\varphi(N)\) and \(h=f/2\). We will show that one triangle per nondegenerate primitive orbit gives a basis for the exterior image of the cut, and that the vectors are independent even modulo \(p\).

\subsection{The unit lattice}
Let \(\Lambda\) be the free abelian group on the \(h\) unit classes modulo sign. For a unit \(u\) write \(e_{\bar u}\) for the corresponding generator. Set \(e_0=0\) and
\[
 e_{p^ku}=\sum_{\substack{w\bmod N\\w\equiv u\bmod p^{a-k}}}e_{\bar w}
 \qquad(0\le k<a).
 \tag{11}
\]
The \(p\)-distribution gives this expression by iteration. Conversely the sums satisfy that distribution by partitioning the unit lifts. Hence \(Y=\mathbb Q\otimes_{\mathbb Z}\Lambda\). Only nonzero targets are used.

Since the symmetric tensors lie in the image of \(D_N\), its cokernel dimension equals the codimension in \(\bigwedge^2Y\) of the span of the vectors
\[
 R(x,y)=e_x\wedge e_y+e_y\wedge e_z+e_z\wedge e_x,\qquad z=-x-y.
\]
These are the exterior projections of \(D_N(x+y,y)\). A zero coordinate or a repeated coordinate gives zero. A triple is primitive when it has a unit coordinate. For a nonprimitive triple with no zero coordinate,
\[
 R(px,py)=\sum_{i,j\bmod p} R(x+iL,y+jL),
\]
because the lifts of any two coordinates occur once each and determine the third. The minimum valuation decreases by one, so primitive triangles span.

Among the \(N^2-L^2\) primitive ordered triples, each of the three zero conditions and three repetition conditions excludes \(f\) triples. These conditions do not intersect on primitive triples, since \(2,3\) are units. A set of three distinct nonzero residues cannot be invariant under negation. Each remaining orbit under permutations and global sign therefore has size twelve, and the triangle changes by the sign of the permutation. Choose one representative per orbit, giving
\[
 t=\frac{N^2-L^2-6f}{12}
 \tag{12}
\]
vectors in \(\bigwedge^2\Lambda\). At \(N=5\) we have \(t=0\), so the family is empty.

\subsection{All nonunit contributions to a relation}

Suppose there is a relation among these representatives over \(\mathbb F_p\). Extend its coefficients to \(T(x,y)\) on triples \((x,y,-x-y)\), alternating in the three positions, unchanged by global negation, and zero on imprimitive triples and on triples with a zero or repeated entry. Summing \(T(x,y)R(x,y)\) over all ordered pairs gives twelve times the relation. By cyclic symmetry the same sum equals \(3\sum_{x,y}T(x,y)e_x\wedge e_y\), which thus vanishes. Put
\[
 \Delta(x,y)=T(x,y)+T(x,-y)
 =T(x,y)-T(x-y,y)=T(x,y)-T(x,y-x).
\]
Global negation and exchange of the outer slots give \(T(x,-y)=T(-x,y)=-T(x-y,y)\). Swapping the last two slots gives \(T(x,-y)=-T(x,y-x)\). The function \(\Delta\) is separately even and alternating. For \(s\bmod L\) and unit \(y\bmod N\), put
\[
 C(s,y)=T(ps,y),\quad
 B(s,y)=\Delta(ps,y)=C(s,y)-C(s,y-ps),\quad
 H(s,y)=\sum_{j=0}^{a-2}B(p^js,y).
\]
The last sum is zero if \(a=1\). In \(H\), a first argument modulo \(N\) will always be reduced modulo \(L\).

For units \(x,y\) we obtain
\[
 T(x,y)-T(x-y,y)=H(y,x)-H(x,y).
 \tag{13}
\]
Indeed, for \(\bar x\ne\bar y\) the indices whose expressions (11) contain \(e_{\bar x}\) are precisely \(\pm p^k x\) for \(0\le k<a\), each with multiplicity one. If both indices are nonunits, the triple is imprimitive and \(T\) vanishes. Summing over the two independent signs of an ordered pair of indices gives twice \(\Delta\), and the reversed ordering contributes the same coefficient to the wedge. After division by four, the coefficient of \(e_{\bar x}\wedge e_{\bar y}\) is \(\Delta(x,y)+H(x,y)-H(y,x)\). If \(x=\pm y\), (13) holds by symmetry. In particular every positive valuation contributes to \(H\).

If \(a=1\), repeated subtraction of \(y\) from \(x\) reaches zero by (13). Suppose \(a\ge2\). Telescope the \(p\) successive subtractions from \(ps\) to \(ps-py\). The first difference is \(B(s,y)\) and the remaining initial coordinates \(ps-iy\), \(1\le i<p\), are units. Consequently
\[
 C(s,y)-C(s-y,y)=B(s,y)
 +\sum_{i=1}^{p-1}\big(H(y,ps-iy)-H(ps-iy,y)\big).
 \tag{14}
\]

\subsection{A weighted finite difference}

For a fixed \(1\le u<p\) write \(y=u+pv\), so \(s,v\) range modulo \(L\). Use the basis \(b_i(s)b_j(v)\), where \(b_i(z)=\binom zi\bmod p\) for \(0\le i<L\). Indeed, \((1+w)^L=1+w^L\) over \(\mathbb F_p\) makes these functions periodic even for negative integer representatives, and their one-variable evaluation matrix at \(0,\ldots,L-1\) is unitriangular. Give a basis term weight \(i+3j\), and give a function its largest nonzero weight over all slices \(u\). The zero function has weight \(-\infty\).

Products have weight at most the sum of the weights. To see this, expand products of binomial polynomials in the Newton basis over the integers. The expansion coefficients are integral by finite differences and each variable degree is bounded by the sum of its two degrees. Indices at least \(L\) vanish on the chosen representatives. We discard them there before making any substitution, using only the remaining periodic basis functions. More generally the Newton expansion of an integer-valued polynomial in two variables of total degree \(d\) uses only indices with \(i+j\le d\).

For integers \(A,B_0,E,D,J,K\), the substitutions
\[
 s'=A+p(B_0s+Ev),\qquad v'=D+Js+Kv
\]
do not increase weight. In fact \(b_i(s')\) is the coefficient of \(w^i\) in
\((1+w)^A(1+w^p)^{B_0s+Ev}\) modulo \(p\). Its weight is at most \(3\lfloor i/p\rfloor\), by the total-degree bound. Likewise \(b_j(v')\) has weight at most \(3j\).

Suppose \(C\ne0\) has weight \(d\). As \(C(0,y)=0\), all its terms have \(i>0\). In passing to \(B\), the shift \(v\mapsto v-s\) and subtraction remove the term of order zero. By Vandermonde's identity each positive order \(k\) replaces \(b_j(v)\) by \(b_{j-k}(v)b_k(-s)\) up to sign, decreasing weight by at least \(3k-k=2k\). Thus \(B\) and \(H\) have weight at most \(d-2\), since \(s\mapsto p^js\) for \(j\ge1\) is one of the permitted substitutions.

For \(1\le i<p\), write \(-iu=u_i+pm_i\) with \(1\le u_i<p\). The term \(H(y,ps-iy)\) uses slice \(u_i\) and arguments \((u+pv,s-iv+m_i)\). The term \(H(ps-iy,y)\) uses slice \(u\) and arguments \((-iu+p(s-iv),v)\). Both substitutions preserve the bound \(d-2\). This treats the carry \(m_i\) without requiring any polynomial dependence on the slice.

The left side of (14) has weight exactly \(d-1\). The contribution of order one in the shift \(s\mapsto s-u-pv\) to the difference on \(b_i(s)b_j(v)\) is \(u b_{i-1}(s)b_j(v)\). For orders \(k\ge2\), the factor \(\binom{-u-pv}{k}\) has weight at most \(3\lfloor k/p\rfloor\), by the same power-series argument. Thus the loss is at least \(k-3\lfloor k/p\rfloor\ge2\) for \(p\ge5\). The order-one terms of weight \(d-1\) cannot cancel since \(u\ne0\bmod p\) and the indices \((i-1,j)\) are distinct. This contradicts (14).

It follows that \(C=B=H=0\). For fixed unit \(y\), subtraction of \(y\) from any unit \(x\) eventually reaches a multiple of \(p\), so (13) gives \(T(x,y)=0\). Alternation and the support condition give \(T=0\) everywhere. Independence modulo \(p\) follows and hence independence over \(\mathbb Q\) by an integral minor. Finally \(\binom h2-t=f(N-5L+6)/24\), which completes the proof of Theorem~\ref{thm:defect}.

\section{The dimension left by standard relations}
Fix \(N\ge3\), let \(G=\mathbb Z/N\mathbb Z\), and retain \(h,\nu,s,t(N)\) from \S1. We use distribution in the form of \cite[(14), (18)]{Z}. All statements in this section concern spaces presented over \(\mathbb Q\).

\subsection{The presentation in degree two}

Write \(A_x=L_N(1\mid x)\) for \(x\ne0\), \(Z_x=L_N(2\mid x)\) for every \(x\), and \(X(x,y)=L_N(1,1\mid x,y)\) for \(x\ne0\). Throughout the proof these are formal symbols. The weight-one space \(A\) has relations
\[
 D_x=A_x-A_{-x}=(1-2x/N)\tau\quad(0<x<N),\qquad
 A_a=\sum_{dx=a} A_x\quad(0\ne a\in dG,\ d\mid N)
\]
by \cite[(11), (12)]{Z}, where \(\tau=D_1/(1-2/N)\). Set \(D_0=0\). The even summand is the space \(Y\) of the cut calculation, with \(e_x=(A_x+A_{-x})/2\) for \(x\ne0\) and \(e_0=0\).

Adjoin products in \(\operatorname{Sym}^2 A\). The complete system in weight two is
\[
\begin{aligned}
 X(x,y)+X(y,x)&=A_xA_y-Z_{x+y} &&(x,y\ne0),\\
 X(x,y)+X(x+y,-y)&=A_xA_{x+y} &&(x,x+y\ne0),\\
 X(x,-x)&=X(x,0)+Z_x &&(x\ne0),
\end{aligned}                                                       \tag{15}
\]
and, for \(d\mid N\),
\[
 Z_a=d\sum_{dx=a}Z_x\quad(a\in dG),\qquad
 X(a,b)=\sum_{dx=a,\ dy=b}X(x,y)\quad(a,b\in dG,\ a\ne0).          \tag{16}
\]
In particular the first distribution includes \(a=0\) and the second includes \(b=0\), by \cite[(14)]{Z}. Every product can be eliminated by the shuffle equation in (15). The first two equations together then give \cite[(21)]{Z}. Passing from unrestricted symmetric products to \(\operatorname{Sym}^2 A\) imposes exactly the multiples of the weight-one relations \cite[(13)]{Z}, which exhaust the lifts in this degree. The comparison with one divergent letter gives \cite[(22)]{Z}, the third equation in (15). With two divergent letters the stuffle value \((T^2-Z_0)/2\) is sent to the shuffle value \(T^2/2\) by the regularization map. This gives no further equation.

For completeness, the regularized distribution identity \cite[(18)]{Z} also has no further content in degree two. Fix \(0\ne a\in dG\), let \(U=\ker(d:G\to G)\), and let \(R=\{x:dx=a\}\). The coefficient of \(x_1x_{\xi^a}\) for a primitive \(N\)-th root \(\xi\) gives
\[
 A_a\sum_{u\in U\setminus\{0\}}A_u
 =\sum_{\substack{u\in U\setminus\{0\}\\v\in R}}X(u,v)
       -\sum_{v\in R}X(v,-v)+X(a,-a).                              \tag{17}
\]
Indeed the coefficient of \(x_1x_{\xi^a}\) before distribution is \(-X(a,-a)\) by shuffle regularization. Moving this term to the other side accounts for the plus sign in (17). The last term here has the opposite sign to that in \cite[(25)]{Z}. The following computation from the defining relations makes the sign explicit. To deduce (17) directly, sum
\(A_uA_v=X(u,v-u)+X(v,u-v)\) over the indicated \(u,v\). Translation by \(-u\) permutes \(R\), and the second summand runs over the fiber above \((a,-a)\) with the antidiagonal omitted. Use (16) and weight-one distribution. Both sides of \cite[(18)]{Z} satisfy shuffle through degree two and agree in degree one. Thus the coefficient at \(x_1^2\) is forced by the square of the degree-one coefficient, and coefficients at words ending in \(x_0\) are forced by shuffling \(x_0\) with the other letter. All remaining words are convergent. This is the weight-two implication proved by Bachmann and Yaddaden \cite[Theorem I, Theorem 2.10 and Proposition 2.11]{BY}. We have included the coefficient calculation to fix the signs in our notation.

\subsection{The one-variable distributions}

We compute dimensions on dual spaces. Extending scalars to \(\mathbb C\) leaves the ranks unchanged. For a character \(\chi\) of \(G^\times\) of conductor \(c\), the component on exact-order \(m\) indices, written as \(u/m\) in \(\tfrac1N\mathbb Z/\mathbb Z\), has values \(z_m\chi(u)\) if \(c\mid m\), and is zero otherwise. Indeed \(G^\times\) acts transitively on these indices with stabilizer the kernel of reduction modulo \(m\). For
\(B_a=d^j\sum_{dx=a} B_x\) at nonzero targets, \(j=0,1\), the step \(m\to mp\), \(mp\mid N\), \(m>1\), \(c\mid m\), gives
\[
 z_{mp}=
 \begin{cases}
 z_m/p^{j+1},&p\mid m,\\[2pt]
 (1-p^j\chi(p)^{-1})z_m/[p^j(p-1)],&p\nmid m.
 \end{cases}                                                       \tag{18}
\]
In the second line \(\chi(p)\) is evaluated using the primitive character of conductor \(c\), since \(p\nmid c\). The unique lift of order \(m\) in this case is indexed by \(p^{-1}u\bmod m\). When \(c\nmid m\) the equation is automatic by equivariance. Prime steps generate all distributions by successive lifting, and the multipliers commute since a step at one prime leaves the valuation at every other prime unchanged.

For \(j=0\) every nonprincipal even character has one free coordinate at its conductor. The principal character has one free coordinate at each prime dividing \(N\), with the mixed levels zero, since there is no distribution at the identity. Thus \(\dim Y=h-1+\nu=s-1\). The odd part of \(A\) has dimension one since the prescribed differences satisfy distribution by the multiplication formula for \(B_1(t)=t-1/2\) at nonzero targets. Hence \(\dim A=s\). For \(j=1\) each odd character has one free coordinate. The equation at zero holds by cancellation, so the odd parts of the \(Z_x\) have \(h\) degrees of freedom.

\subsection{Extending the product functionals}

In a scalar solution of (15)--(16), write \(A_xA_y\) for the value of a symmetric bilinear form on \(A\), using the same convention for products involving \(\tau\) and differences. The two boundary values are
\[
 X(x,0)=A_x^2/2,\qquad X(x,-x)=A_x^2/2+Z_x .
\]
The stuffle at \((x,-x)\) gives \(S_x:=Z_x+Z_{-x}=-Z_0-D_x^2/2\) for \(x\ne0\).

On triples \((x,y,z)\) with \(x+y+z=0\) and all entries nonzero use the involutions
\(S(x,y)=(y,x)\) and \(T(x,y)=(x+y,-y)\). They transport a scalar to the corresponding right-hand side of (15) minus that scalar. The rotation \(TS\) sends \((x,y)\) to \((x+y,-x)\) and increments the scalar by
\[
 A_y(A_{x+y}-A_x)+Z_{x+y}.
\]
The six successive pairs are \((x,y),(-z,-x),(y,z),(-x,-y),(z,x),(-y,-z)\). The total increment is
\[
 S_x+S_y+S_z-D_xD_y-D_yD_z-D_zD_x
   =-3Z_0-\tfrac12(D_x+D_y+D_z)^2.
\]
The positive representatives sum to \(N\) or \(2N\), so \(D_x+D_y+D_z=\pm\tau\). Applying the identity to \((1,1,-2)\), valid even at \(N=3\), gives \(Z_0=-\tau^2/6\). It follows that
\[
 (Z_x+Z_{-x})/2=-B_2(x/N)\tau^2,\qquad B_2(t)=t^2-t+1/6
\]
for \(0\le x<N\). These values satisfy (16) by Bernoulli multiplication.

Conversely choose the symmetric bilinear form and the odd dilogarithm coordinates arbitrarily. The transports now square to the identity and the six-step increment is zero, so they induce an affine action of the abstract dihedral group of order twelve on the space of sections over nonzero triples. Averaging the zero section over the group gives a fixed section, including on orbits with stabilizers. For a target with all three entries nonzero every lift also has three nonzero entries. Each involution permutes the relevant fibers. In the product terms the pairs \((x,y)\) and \((x,x+y)\) range independently over their respective coordinate fibers by unimodularity, so the sums of the bilinear terms give the target bilinear terms. Each dilogarithm index occurs \(d\) times. Thus each transport preserves the fiber-sum identities, and so does the average.

On the boundary \(b=0\), summing shuffle over \(x,x'\in R\) gives
\[
 2\sum_{x\in R,\ y\in U}X(x,y)=A_a^2.
\]
On \(b=-a\), the path
\[
 (x,-v)\xrightarrow{T}(x-v,v)\xrightarrow{S}(v,x-v)
 \xrightarrow{T}(x,v-x)\xrightarrow{S}(v-x,x)\xrightarrow{T}(v,-x)
\]
for \(x\ne v\) gives
\[
 X(x,-v)+X(v,-x)=A_xA_v+(A_x-A_v)D_{x-v}+Z_x+Z_v.
\]
At \(x=v\) this is the boundary formula. Summing over \(x,v\in R\) kills both difference terms since \(D\) is odd on \(U\), and yields \(A_a^2+2Z_a=2X(a,-a)\). This proves (16) on both boundary fibers. Every choice of product pairing and odd dilogarithm functional therefore extends, accounting for exactly \(\binom{s+1}{2}+h\) dimensions before counting the kernel of the restriction.

\subsection{The homogeneous kernel}

Set all products and \(Z\)'s to zero. The remaining \(X\)'s vanish on the boundary. Extend by zero to \(x=0\). They are alternating on triples \((x,y,-x-y)\) and invariant under simultaneous negation. Indeed \(S\) is a transposition, \(T\) a transposition followed by negation, and \((TS)^3\) acts by negation with positive sign. These symmetries conversely imply (15). Distribution for \(x=0\) follows by transposition, and at the origin by cancellation. Hence the kernel is the alternating, globally even component of the dual ordinary distribution of rank two.

As in \cite[Theorem 4.14(ii)]{K}, the rational distribution module is equivariantly isomorphic to the permutation module on primitive pairs modulo \(N\). We include the finite argument to specify the behavior at imprimitive levels. Decompose the free module on pairs of points of \(\tfrac1N\mathbb Z/\mathbb Z\) as \(\bigoplus_{m\mid N}C_m\), where \(C_m\) is the permutation module on primitive pairs modulo \(m\), including \(C_1\) at the origin. A primitive pair \(u\bmod m\) labels the point \(u/m\), of exact order \(m\). For \(f\mid m\), let \(\iota_{f,m}[u]\) be the sum of \([w]\) over all primitive pairs modulo \(m\) with \(w\equiv u\bmod f\). Indeed, \((m/f)(w/m)=u/f\) is exactly this congruence. Reduction preserves primitivity, so \(\iota_{m,mp}\iota_{f,m}=\iota_{f,mp}\) whenever \(mp\mid N\). Distribution imposes
\[
 \iota_{m,mp}(v)=
 \begin{cases}
 v,&p\mid m,\\
 (1-\langle p^{-1}\rangle)v,&p\nmid m,
 \end{cases}
\]
with the right side in \(C_m\). Here angle brackets denote scalar permutation. In the second case the unique omitted pair is \(p^{-1}v\) of order \(m\). At \(m=1\) the right side is zero. These prime steps generate all the distribution relations.

Set \(W_1=C_1\). For \(j\ge1\) let \(W_{p^j}\) be the orthogonal complement of \(\iota_{p^{j-1},p^j}C_{p^{j-1}}\) in the permutation basis of \(C_{p^j}\). These subspaces are stable under the linear group. For general \(f\) take the tensor product \(W_f\) of the complements at the exact prime powers dividing \(f\). The Chinese remainder theorem identifies reduction of pairs with componentwise reduction, so tensoring the primary splittings gives
\[
 C_m=\bigoplus_{f\mid m}\iota_{f,m}W_f.
\]
The action on the summand indexed by \(f\) factors through level \(f\). Define a map to \(\bigoplus_{f\mid N}W_f\) by sending \(\iota_{f,m}w\) to
\[
 \prod_{\substack{p\mid m\\p\nmid f}}(1-\langle p^{-1}\rangle)w
 \quad\in W_f.
\]
For a step from \(m\) to \(mp\) the product is unchanged if \(p\mid m\). Otherwise it acquires the factor \(1-\langle p^{-1}\rangle\), since scalar permutations commute with reduction. Thus the map descends to the distribution quotient. Together the inclusions of the \(W_f\) at their respective levels \(f\) give a right inverse. It is surjective onto the quotient by successive application of the prime steps from \(m\) down to \(f\), hence is also a left inverse. This gives the required equivariant isomorphism with \(C_N\) without assuming that the individual top-level symbols remain independent in the quotient.

A triple with repeated coordinates has a transposition in its stabilizer. At a zero coordinate, swapping the other two and negating stabilizes the triple with negative sign. Every distinct nonzero triple has trivial stabilizer under permutations and global sign. Indeed invariance of the set of three entries under negation would force a fixed point and an opposite pair, hence a zero by the sum condition. The only other possibility, three distinct elements of order dividing two, is impossible in a cyclic group. For \(N\ge4\) the \(J_2(N)\) primitive triples include \(3\varphi(N)\) with a zero and \(3\varphi(N)\) with a repetition. The latter have the form \((u,u,-2u)\) up to permutation, with \(u\) a unit. These counts are disjoint for \(N\ge4\). At \(N=3\) no triple qualifies. Each surviving orbit has size twelve and contributes one dimension, giving \(t(N)\). Killing the products leaves the \(h\) odd dilogarithm coordinates and this kernel. This proves the two dimension formulas of Theorem~\ref{thm:standard}.

\section{Comparison of dimensions}\label{sec:compare}
For \(N\ge3\) write \(\mathcal H_N\) for the homogeneous solution space in \S8.4. An alternating form \(B\) on \(Y\) gives a function in \(\mathcal H_N\) by
\[
 (x,y)\longmapsto B(R(x,y)),\qquad
 R(x,y)=e_x\wedge e_y+e_y\wedge e_z+e_z\wedge e_x,\quad z=-x-y.
\]
For a target with no zero entry, each ordered pair of coordinates runs independently through its two lift fibers. Thus each summand satisfies distribution by the two weight-one identities. If one entry is zero, interchanging the other two and negating the triple is a sign-reversing permutation of the fiber. No distribution at \(e_0\) is needed.

Since \(R(x,y)\) is the exterior projection of \(D_N(x+y,y)\), the calculation in \S1 identifies the kernel on forms with \(\ker\beta_N\). The image is therefore canonically isomorphic to \(\operatorname{im}\beta_N\). The codimension of this copy of \(\operatorname{im}\beta_N\) in \(\mathcal H_N\) is
\[
 t(N)-\binom{s-1}{2}+\kappa(N)=\delta(N).
\]
At \(p^a\), \(p\ge5\), the independence proved in \S7 gives equality of this image with \(\mathcal H_N\), since \(s-1=h\). This concludes the proof of Theorem~\ref{thm:standard}.

\subsection{Squares and cubes}
Substitution in Theorems~\ref{thm:defect} and~\ref{thm:standard} proves Corollary~\ref{cor:zhao}. Let \(K_{\rm Z}\) and \(U_{\rm Z}\) be the respective predictions for the kernel dimension and the standard bound in \cite[Conjecture 8.8(a)]{Z}. Explicitly,
\begin{align*}
 K_{\rm Z}&=p^2(p-1)(p-2)(p-3)(p-4)/24,\\
 U_{\rm Z}&=(5p^6-2p^5-29p^4+74p^3-48p^2+24)/24.
\end{align*}
We obtain
\[
 k(p^3)-K_{\rm Z}=U_{\rm Z}-\mathrm{SR}(p^3)
 =\frac{p^2(p-1)(p-5)(2p-3)}{12}.
\]
Both differences vanish at five and are strictly positive at every prime \(p>5\). Thus \(d(2,p^3)\le U_{\rm Z}\) for all \(p\ge5\). For \(p>5\) the kernel dimension is strictly larger than \(K_{\rm Z}\), and the strict inequality \(d(2,p^3)\le\mathrm{SR}(p^3)<U_{\rm Z}\) rules out sharpness of \(U_{\rm Z}\) in part (b). For example
\[
 k(343)=1274,\quad K_{\rm Z}=735,\qquad
 \mathrm{SR}(343)=20630,\quad U_{\rm Z}=21169.
\]
Hirose already recorded \(1274\) in \cite[Table 1]{H} and noted a discrepancy at seven. For clarity, \(K_{\rm Z}\) denotes the expression in the journal version of \cite{Z}. It is \(p-4\) times the expression in \cite[(6.3)]{H}, which evaluates to \(245\) at seven. Completeness of the standard relations for the complex values requires a further comparison of dimensions.

\subsection{Non-standard relations}
With \(\Gamma_N\) as in \S1.4, the weight-two bound of Deligne and Goncharov \cite[Corollary 5.25(iii)]{DG} is \(D(2,N)=s^2-\nu+1\), as in \cite[(36)]{Z}. By the motivic dimension formula in \cite[\S6, after (6.1)]{H}, the motivic space of weight-two cyclotomic multiple zeta values has dimension
\[
 M(N)=(s-1)^2+\varphi(N)+\nu-\kappa(N)=D(2,N)-\kappa(N).
\]
It follows that \(\delta(N)=\mathrm{SR}(N)-M(N)\). Since evaluation gives \(d(2,N)\le M(N)\), the number of linearly independent numerical relations modulo the standard relations is at least \(\delta(N)\). Equality in this count would require \(d(2,N)=M(N)\), the conditional step in \cite[(38)]{Z}.

For example, let \(N=p^a\), \(p\ge5\). Here \(\mathrm{SR}(N)=M(N)\), so the space of numerical relations modulo the standard ones has dimension exactly \(M(N)-d(2,N)\). Thus injectivity of the period map on this weight-two motivic space would imply that all numerical relations are standard, giving in particular part (b) of Zhao's Conjecture~8.7 at squares. Theorems~\ref{thm:defect} and~\ref{thm:standard} are independent of this assumption. In \S\ref{sec:numerical} we prove the required numerical lower bound using the fixed line and realization results cited there.

\begin{corollary}\label{cor:excess}
Let \(N\ge4\). For a prime power \(p^a\) with \(p\ge5\) one has \(\delta(p^a)=0\). If \(2\mid N\) or \(3\mid N\), then
\[
 \delta(N)=\frac{J_2(N)}{12}-\binom{s}{2}+\nu-1+b(N),
\]
and \(\delta(N)>0\) except at \(N=4,6,9\), where \(\delta(N)=0\). In addition, if \(5\mid N\) and \(N\) has another prime divisor, then \(\delta(N)>0\).

\end{corollary}
\begin{proof} For the prime powers in the first assertion, Theorem~\ref{thm:defect} gives
\[
 \kappa(p^a)=\frac{(p-1)p^{a-1}\big((p-5)p^{a-1}+6\big)}{24}
 =\binom{h+1}{2}-\frac{J_2(p^a)}{12}.
\]
Here \(\nu=1\), so \(\delta=0\). At levels divisible by \(2\) or \(3\) Theorem~\ref{thm:defect} gives \(\kappa=b\).

For the strict inequalities we only need \(\kappa\ge0\). We have
\[
 \frac{J_2(N)}{12}=\frac{h^2}{3}\prod_{p\mid N}\left(1+\frac{2}{p-1}\right),
 \qquad
 2\delta=\frac{J_2(N)}6-h^2-(2\nu-1)h-(\nu-1)(\nu-2)+2\kappa.
\]
Fix \(q\in\{2,3,5\}\) dividing \(N\). For every other prime \(p\mid N\), the integer \(2h/(p-1)\) is divisible by \(q-1\). Keeping the constant and linear terms in the product over \(p\ne q\) yields
\[
 \frac{J_2(N)}{12}\ge\frac{q+1}{3(q-1)}
              \big(h^2+(q-1)(\nu-1)h\big).
\]
If \(q=2\), this gives \(2\delta\ge h(h-1)-(\nu-1)(\nu-2)\). For \(\nu\ge3\), the odd prime factors give \(h\ge2^{\nu-1}\), so the right side is positive. For \(\nu\le2\), vanishing of \(\delta(N)\) requires \(h=1\), leaving only \(4\) and \(6\) among the even levels under consideration.

If \(N\) is odd and \(q=3\), then
\[
 6\delta\ge h^2+(2\nu-5)h-3(\nu-1)(\nu-2).
\]
For \(\nu=1\) one has \(h\ge3\), with equality only at \(9\). For \(\nu\ge2\) we have \(h\ge4^{\nu-1}\), and the displayed lower bound is positive. Direct substitution at \(4,6,9\) gives zero in each case.

Finally, for \(q=5\) and \(\nu\ge2\), we obtain \(2\delta\ge(2\nu-3)h-(\nu-1)(\nu-2)>0\), since \(h\ge2^{\nu-1}\). \end{proof}

In the terminology of \cite[Definition 8.1]{Z}, a level \(N\ge4\) is non-standard unless it is a power of a prime at least five. Thus at each non-standard level divisible by two, three or five other than \(4,6,9\), there is a non-standard relation in weight two. For these levels this confirms the suggestion about weight two in the remark following \cite[Conjecture 9.3]{Z}. The assertion in Conjecture~9.3 about all sufficiently large weights is a separate question.

For the sharpness question in \cite[Conjecture 9.3]{Z}, the boundary lower bound gives \(d(2,N)\le D(2,N)-b(N)\). Consequently \(D(2,N)\) is not sharp at any non-standard level with \(b(N)>0\). At \(N=34\), the subgroup generated by \(2,-1\) modulo \(17\) has order \(8\). Thus \(\kappa(34)=1\), and
\[
 d(2,34)\le 98 < 99=D(2,34),\qquad \mathrm{SR}(34)=127 .
\]
Similarly \(\langle3,-1\rangle\) has order \(6\) modulo \(13\), so \(\kappa(39)=1\) and \(d(2,39)\le194<195=D(2,39)\). The values \(k(34)=k(39)=1\) agree with \cite[Table 1]{H}. For comparison, the \(k\)-row in \cite[Table 1, p.~22]{Z} lists zero at these two levels. Both strict numerical inequalities also follow directly from Hirose's lower bound \cite[Theorem 50]{H} and the motivic dimension formula. The small-prime formula determines the exact motivic defect at every level divisible by \(2\) or \(3\).

\section{The numerical dimension in weight two}\label{sec:numerical}

In \S9 we obtained \(d(2,N)\le M(N)\). Here we prove equality using the fixed line test of \cite[Corollary 7.2]{Mon} and the realization theorem of \cite[Lemma 3.1 and Appendix A]{Odd}. We also compute the dimension added by any family of double values to the span of the products and single values.

Goel \cite[Theorem 1.3(1)]{Goel} gives the transfer from motivic to numerical dimensions in all levels and weights, using the mixed Tate period theorem cited there and its inputs. Accepting that transfer, one obtains the dimension formula below directly from \cite[\S6, after (6.1)]{H}. Under his hypotheses (M) and (Z), Liang \cite[Proposition 3.1 and Appendix A]{Liang} proves injectivity of evaluation at the comparison point for the tensor category generated by a finite family of path objects on punctured affine lines. We use the finite direct sum argument of Zhang \cite{Zhang}, hereafter V3, and specify the objects and comparisons needed in weight two.

\subsection{The numerical space and the choice of basis}

Let \(N\ge3\), retain \(h,\nu,s\) from \S1, and put
\[
 m=s-1,\qquad r_N=\binom m2-\kappa(N),\qquad
 T=2\pi i,\quad \tau=T/2,\quad \xi=\exp(T/N).
\]
By \S9, \(r_N\) is the rank of the triangles \(R(x,y)\) in \(\bigwedge^2Y\). We now use the symbols of \S8 for the actual complex values. Indices are taken modulo \(N\), and logarithms have their principal values. Write
\[
\begin{aligned}
 A_x&=-\operatorname{Log}(1-\xi^x),&
 E_x&=(A_x+A_{-x})/2=-\log|1-\xi^x| &&(x\ne0),\\
 Z_y&=\operatorname{Li}_2(\xi^y),&
 Z_y^-&=(Z_y-Z_{-y})/2,\\
 X(x,y)&=\sum_{n>k\ge1}\frac{\xi^{nx+ky}}{nk},&
 C(x,y)&=(X(x,y)+X(-x,-y))/2 &&(x\ne0).
\end{aligned}
\]
Set \(E_0=0\). Let \(V_N\) be the rational span of the \(Z_y\) and \(X(x,y)\), and let \(V_N^0\) be the rational span of all \(Z_y\) and all products of two weight-one values. For \(x,y\ne0\), multiply the two finite sums for the logarithms, split the product according to the order of the indices and take limits. The first identity of (15) follows, giving \(V_N^0\subset V_N\). For \(0<x<N\) we have \(A_x-A_{-x}=(1-2x/N)\tau\), so \(\tau\) belongs to the rational weight-one span.

In \(\Gamma_N\) of \S1.4 put \(\lambda_x=[1-\xi^x]\) for \(x\ne0\) and \(\lambda_0=0\). Distribution and \(\lambda_{-x}=\lambda_x\) give a surjection \(Y\to\Gamma_N\) sending \(e_x\) to \(\lambda_x\). To see that this is an isomorphism, first sum the classes \([1-\zeta]\) over the nonidentity \(q\)-th roots \(\zeta\) for each prime \(q\mid N\). This gives the classes \([q]\), hence \(\nu\) invariant vectors separated by valuations. For each nonprincipal even character modulo \(N\), let \(\psi\) be the inducing primitive character of conductor \(f\). Over \(\mathbb C\) take the vector
\[
             \sum_{a\in(\mathbb Z/f)^\times}
                       \overline\psi(a)\lambda_{aN/f}.
\]
The Galois action on the classes with the coefficients fixed places these vectors in distinct character spaces. The linear extension of the logarithm of the absolute value takes this vector to \(-g(\overline\psi)L(1,\psi)\ne0\), where \(g\) denotes the primitive Gauss sum. Indeed expand the logarithm in the open disk, pair \(a\) with \(-a\) and take the radial limit. Working at the primitive conductor avoids local factors that can vanish in weight one. With the invariant part we have \(h-1+\nu=m\) independent vectors. The dimension calculation in \S8.2 proves the isomorphism.

Choose \(I\) so that the \(\lambda_i\), \(i\in I\), form a basis of \(\Gamma_N\), and let \(U\) represent the units modulo \(N\) up to sign. Choose a set \(J\) of ordered pairs such that
\[
 R(x,y)=\lambda_x\wedge\lambda_y+\lambda_y\wedge\lambda_z+
         \lambda_z\wedge\lambda_x,\qquad z=-x-y,\qquad (x,y)\in J
\]
form a basis of the span of all triangles. For \(R(x,y)\ne0\) the three entries are nonzero and the three chord lengths are distinct. Equal lengths would give equal or opposite indices, either of which forces \(R=0\). Permuting the triple changes at most the sign of \(R\). We put the longest chord second, at \(y\). At \(N=p^a\), \(p\ge5\) prime, \S7 allows \(I=U\) and one representative from each orbit of primitive triples with distinct nonzero entries under permutations and simultaneous negation.

\begin{theorem}\label{thm:numerical}
Let \(N\ge3\). Assume the fixed line test of \cite[Corollary 7.2]{Mon} and the comparison of \cite[Lemma 3.1 and Appendix A]{Odd}. Then
\[
 d(2,N)=\dim_{\mathbb Q}V_N
       =\binom{s+1}{2}+h+r_N=s^2-\nu+1-\kappa(N).                 \tag{B1}
\]
The following rational basis of \(V_N\) remains linearly independent over \(\overline{\mathbb Q}\).
\[
\begin{array}{ll}
\text{real} & \tau^2,\quad E_iE_j\ (i,j\in I,\ i\le j),\quad
                       C(x,y)\ ((x,y)\in J),\\[2pt]
\text{purely imaginary} & \tau E_i\ (i\in I),\quad Z_u^-\ (u\in U).
\end{array}                                                        \tag{B2}
\]
The rank of any family of double values modulo \(V_N^0\) is given by (B8). The space of numerical relations modulo the standard ones has dimension \(t(N)-r_N\). If \(N=p^a\) with \(p\ge5\) prime and \(a\ge1\), all rational linear relations in weight two are standard.
\end{theorem}

\subsection{The ordered cut and a correction to the real part}

We first prove that (B2) spans \(V_N\). This step is independent of both external results. Use the effective motivic period algebra \(H=H(K,\Gamma_N)\) of \cite[\S1.2, Example 15, Theorem 19 and (6.1)]{H}, with \(K=\mathbb Q(\mu_N)\). Write \(T^{\mathfrak m}\) for the Tate period and put \(\mathcal A=H/T^{\mathfrak m}H\). Superscripts \(\mathfrak m\) and \(\mathfrak a\) denote motivic lifts and their images in \(\mathcal A\), respectively. The \(E_i^{\mathfrak a}\), \(i\in I\), form a basis of \(\mathcal A_1\), so \(H_1\) is spanned by the \(E_i^{\mathfrak m}\) and \(T^{\mathfrak m}\).

Let \(\partial:\mathcal A_2\to\mathcal A_1\otimes\mathcal A_1\) be the reduced coproduct. Its kernel is the primitive part in weight two. By \cite[Theorem 19 and (3.2)]{H} this part has dimension \(h\) and its generators satisfy oddness and weight-two distribution. On the dual, each odd character component is determined by its coordinate at the conductor. By (18) with \(j=1\), all multipliers from the conductor to \(N\) are nonzero, since \(|q\chi(q)^{-1}|=q\) at each new prime \(q\). Restriction to unit indices is therefore injective on the dual. It follows that the \(Z_u^{-,\mathfrak a}\), \(u\in U\), form a basis of the kernel.

In order of increasing integration variables, \(X(x,y)\) uses \(dt/(t-b)\) with successive letters \(b=\xi^{-x-y},\xi^{-x}\). The first integration gives \(\operatorname{Log}(1-\xi^{x+y}t)\), integrable even when \(x+y=0\). Termwise integration up to \(r<1\) gives \(X(x,y)\) as \(r\uparrow1\) by Abel's theorem. Indeed, for \(y=0\) the coefficients \(n^{-1}\sum_{k=1}^{n-1}1/k\) decrease to zero for \(n\ge3\). For \(y\ne0\) the summand is \(A_y\xi^{nx}/n+O(n^{-2})\). Thus Dirichlet's test applies since \(x\ne0\). Hirose puts the omitted interval first, so the cut is \(D_N(-x-y,-x)=D_N(x+y,x)\), giving
\[
 \partial X^{\mathfrak a}(x,y)
   =e_y\otimes e_x-e_y\otimes e_{x+y}+e_x\otimes e_{x+y}.          \tag{B3}
\]
With \(e_x\) identified with \(\lambda_x\), the logarithm \(E_x\) corresponds to \(-\lambda_x\). The two signs cancel. The exterior projection of (B3) is \(-R(x,y)\), opposite to that of \(D_N(x+y,y)\) in \S9. Simultaneous negation fixes (B3), so \(C^{\mathfrak a}(x,y)\) has the same cut.

From any weight-two word subtract a rational combination of the selected \(C^{\mathfrak m}(x,y)\) to leave a symmetric tensor as its cut. The reduced coproduct of a product of two weight-one elements is the sum of the two tensor orders. Subtracting a combination of the \(E_i^{\mathfrak m}E_j^{\mathfrak m}\) therefore removes the symmetric tensor. Use the primitive basis to remove the remainder in \(\mathcal A_2\). What remains belongs to \(T^{\mathfrak m}H_1\). Taking periods proves the spanning assertion. All entries of (B2) belong to \(V_N\), and taking the half sum and half difference with the conjugate gives the spanning assertions for the real and purely imaginary parts.

The same argument gives an explicit correction. For arbitrary rational coefficients \(b_{xy}\) with \(x\ne0\),
\[
 \begin{gathered}
 \sum b_{xy}R(x,y)=0\quad\Longrightarrow\\[-1pt]
 \sum b_{xy}\left(C(x,y)-
       \frac{E_xE_y-E_yE_{x+y}+E_xE_{x+y}}{2}\right)
       \in\mathbb Q\pi^2 .                                        \tag{B4}
 \end{gathered}
\]
Indeed, the corresponding sum of (B3) is symmetric. Multiplying its factors and dividing by two gives an element with exactly this reduced coproduct, including the diagonal terms. The chosen lifts of the primitive basis have purely imaginary periods, and the real parts of the periods of \(T^{\mathfrak m}H_1\) lie in \(\mathbb Q\pi^2\). Taking real parts proves (B4), including \(y=0,-x,x\) with the convention \(E_0=0\). Thus the corrected real values modulo \(\mathbb Q\pi^2\) define a rational linear map on the span of the triangles.

\subsection{Finite comparison and the fixed line test on a quotient}\label{subsec:finite}

For \((x,y)\in J\) put
\[
     w=\frac{1-\xi^x}{1-\xi^{-y}},\qquad
     1-w=\frac{1-\xi^{x+y}}{1-\xi^y}.
\]
Since the second chord is longest, \(0<|w|<1\) and \(0<|1-w|<1\). We use V3, \S2.1 and Lemmas 3.3--3.4, in the following finite setting.

\smallskip
\noindent\textbf{The finite systems.}
With the geometric presentations and markings of V3, \S\S3--4, take a finite direct sum \(W\) consisting of the unit, the Tate line \(\mathbb Q(-1)\), the Kummer extensions for the \(E_i\), all tensor products of two of these logarithm and Tate objects including self-products, the two-dimensional extensions giving the dilogarithms at nonidentity \(N\)-th roots of unity, and the relative cubes giving the dilogarithms at \(w,\bar w\) for each pair in \(J\). Use separate copies of an object if different rows are needed.

Over a common number field containing the parameters, markings and \(\sqrt{-1}\), and over each further finite extension, require compatible Betti, algebraic de Rham and arithmetic dyadic realizations of these diagrams, with tensor compatibility and exactness on the subquotients and pullbacks used below. On Tate layers and on extensions pulled back from pure layers, require agreement with the standard dyadic realization. On the original sum require this agreement for the Kummer extensions, the two-dimensional extensions at roots of unity and the two successive Kummer extensions of each cube after removing the appropriate twists. Use the same Tate generators throughout. The relevant quotients must admit presentations as in \cite[\S\S5.3 and 8.1]{Mon}.

On these quotients require the fixed line test of \cite[Corollary 7.2]{Mon}. If the Galois translates of a rational Betti row span the full dyadic dual after every finite extension, the only algebraic de Rham column annihilated by that row after comparison is the zero column. One may first multiply the row by a nonzero integer to clear denominators. Our external inputs here are this test and the comparison of realizations in \cite[Lemma 3.1 and Appendix A]{Odd}.

\smallskip
\noindent\textit{Verification of the presentations.}
Using the constructions of V3 and the comparison of realizations cited above, we verify the presentation requirements for these diagrams and their quotients. In particular, we need no comparison conjecture for the numerical values in (B2).

Fix a number field containing the markings. The Kummer pairs are smooth divisor pairs. For a nonidentity root or a disk argument \(b=w,\bar w\), put
\[
 Y_b=\mathbb A^2\setminus\{bt_1t_2=1\},\qquad
 D_b=Y_b\cap\{t_1(t_1-1)t_2(t_2-1)=0\}.
\]
We make the construction over this field at \(b\) itself. In the cohomological convention of \cite[(3.2), Proposition A.18]{DF}, residue gives
\[
 0\longrightarrow\mathbb Q(0)\longrightarrow L_2(b)
 \longrightarrow H^1(\mathbb G_m,\{b^{-1},1\})(-1)\longrightarrow0 ,
 \qquad L_2(b)=H^2(Y_b,D_b).
\]
Indeed the deleted curve, with coordinate \(s=t_1\), meets the two one-faces transversely at the indicated distinct points and misses both zero-faces. Before deletion the relative cohomology is the tensor square of the relative group of the affine line with endpoints \(0,1\). Thus the residue triangle has just the displayed degrees, and both outer terms are mixed Tate. The face map for \(t_2=1\) identifies the first two columns with \(L_1(b)\) by \cite[Theorem 3.4, (3.8), (3.10)]{DF}. These arguments use the relative complexes over the given field and require no base change assertion for a nonproper direct image.

Here are the markings. With \(h'=1-bt_1t_2\), the three forms of \cite[Proposition 3.8 and Lemma 3.10]{DF} on \(s\ne0\) are
\[
 \left(\frac{dh'}b,\ \frac{dh'}{(h')^2},\ \frac{dh'}{h'}\right)
       \wedge\frac{ds}{s}.
\]
The square gives the row \((1,-\operatorname{Log}(1-b),\operatorname{Li}_2(b))\).
Over a small positive circle in \(h'\), take first a path in the \(s\)-fiber from \((1-h')/b\) to \(1\), varying continuously from a choice at \(h'=0\). Its endpoints lie on the two faces. The inner integral is \(\log b-\log(1-h')\), so this tube gives \((0,T,T\log b)\). Using a positive loop about zero in the fiber gives \((0,0,T^2)\). The face coordinate \(1-bt\) gives the negative logarithmic differential, and the residue pair is oriented from \(b^{-1}\) to \(1\). Thus the two successive Kummer classes are \(-[1-b]\) and \([b]\), with the latter twisted by \(\mathbb Q(-1)\). For \(b^N=1\) use the pullback \(P_b\) by \(s\mapsto s^{N+1}\) on the residue pair alone. It acts by \(1\) and \(N+1\) on the endpoint and loop grades. Take the inverse image of the image of \((P_b-1)/N\) on the twisted quotient. The last form belongs to this inverse image since its residue is \(ds/s\), and the square and loop tube give the two rows of V3, Lemma 3.1.

To put a crossing boundary in the class of \cite[\S8.1]{Mon}, apply the suspension of V3, \S2.3, with the four functions \(f_j=t_1,t_1-1,t_2,t_2-1\). The affine variety \(B\) over \(Y_b\) cut out by \(u_jv_j=f_j\) is smooth since the vanishing \(f_j\)'s are independent local coordinates. Write \(\epsilon=\prod_j(1-r_j^*)\) for the projector given by the resets \(r_j:(u_j,v_j)\mapsto(1,f_j)\). With \(B_D\) over \(D_b\) and \(B^\circ\) the locus of invertible \(u_j\), the maps
\[
 \epsilon H^6(B)\longleftarrow\epsilon H^6(B,B_D)
 \longrightarrow\epsilon H^6(B^\circ,B^\circ_D)
 \simeq L_2(b)(-4)
\]
are isomorphisms. Over boundary polydisks scale both factors of each vanishing equation by \(t\in[0,1]\) and its base coordinate by \(t^2\), adjusting the nonvanishing equations with their \(u_j\)'s fixed. The space and its boundary retract onto the same locus, on which resetting a contracting pair followed by retraction is the identity. Thus the relative stalk and the projected absolute stalk vanish. On \(B^\circ=Y_b\times\mathbb G_m^4\) use relative K\"unneth. The closed intersections in the alternating boundary complexes are smooth. Order the branches of each pair consecutively. A reset identifying two labels acts by zero on tuples with repeated image, the two omitted faces cancelling. This gives maps of finite complexes, so the comparisons of \cite[\S\S1.5--1.6, 2.9--2.11]{DG} and \cite[Lemma 3.1 and Appendix A]{Odd} apply before totalization. Faithful scalar extension transfers the Betti isomorphisms and their inverses, with the same four Tate factors.

For the product of two Kummer pairs we apply the same suspension to the four boundary equations. By relative K\"unneth this twists the tensor product just once by \(\mathbb Q(-4)\). Tensoring each remaining unsuspended summand with \(H^4(\mathbb G_m^4)=\mathbb Q(-4)\) thus gives a presentation of \(W(-4)\). This common twist multiplies the comparison pairing by \(T^4\ne0\) and rescales the Galois translates of the row without changing their span. We apply the fixed line test to the twisted quotients and suppress the common shift of Tate indices below.

All subsequent subobjects are motivic. Exactness and naturality on motivic morphisms identify their kernels, quotients and pullbacks in the three realizations. At a point the de Rham maps are algebraic and horizontality is automatic. Take the saturated intersection with the original lattice before passing to a quotient, as in \cite[\S8.1]{Mon}. This also works for subobjects mixing the summands. Finally, for a pulled-back extension of twist \(r=1,2\), clear a denominator to obtain an integral motivic class. With the same positive Tate generators, the integral lifts in \cite[Lemma 3.1]{Odd} and V3, Lemma 3.3 have the same reduction at every \(2^a\), namely the \'etale image of that class modulo \(2^a\). The finite groups \(H^0(G_F,\mu_{2^a}^{\otimes r})\) have vanishing derived inverse limit in degree one. Hence reduction to the inverse limit is injective on continuous \(H^1(G_F,\mathbb Z_2(r))\). The two classes agree, and division by the cleared denominator proves agreement on rational extensions. This applies equally to the original two-step blocks and over every further finite extension. It verifies the finite comparison requirements, leaving the spanning of the row to be checked below.

\smallskip
Let \(e\) be the sum of the marked rational Betti rows, using tensor rows for products. Let \(P\) denote comparison from de Rham columns to Betti coordinates and let \(\rho\) be the arithmetic action. Place algebraic coefficients on the columns. Since all the products are already included as summands, we use V3, Lemma 3.4 on \(W\) only in degree \(d=1\). After enlarging the field of definition to a number field \(F\), we have
\[
 v\in W_{\rm dR}(\overline{\mathbb Q}),\quad ePv=0
  \quad\Longrightarrow\quad e\rho(g)Pv=0\quad(g\in G_F).          \tag{B5}
\]
Here \(G_F\) is the absolute Galois group. We calculate in a common algebraically closed overfield of \(\mathbb C\) and \(\mathbb Q_2\), with embeddings agreeing on the chosen algebraic coefficients. The action \(\rho\) is on the marked coordinate space. No Galois action on the complex periods is needed.

We recall the quotient argument to specify the use of comparison in (B5). Let \(K_0\) be the sum of all motivic subobjects over finite extensions whose Betti realizations are killed by \(e\). By finite dimensionality a finite sum suffices, defined over a common number field. Put \(Q=W/K_0\) and \(T_j=\mathbb Q(-j)\). Over any further finite extension \(L\), the arithmetic equivariant maps from \(T_j\) to \(Q\) are obtained from the rational motivic maps by extension of scalars. Indeed, weight separation forces such maps to factor through \(W_{2j}Q\) in the weight filtration. On the arithmetic side one may use an element of infinite cyclotomic order. Descend from layer \(j\) by successively adjoining lower layers. Write
\[
 Q^{[s']}=W_{2j}Q/W_{2s'-2}Q,\qquad
 0\longrightarrow T_{s'}^{\,n_{s'}}\longrightarrow Q^{[s']}
 \longrightarrow Q^{[s'+1]}\longrightarrow0 .
\]
On the pure layer the assertion follows from the common markings. For \(s'<j\) a lift is unique if it exists. After pullback and twist, the obstruction to lifting lies in
\(\operatorname{Ext}^1_{\operatorname{MT}(L)}
(\mathbf{1},\mathbb Q(j-s'))^{n_{s'}}\).
By compatibility of realizations and the injection of V3, Lemma 3.3,
\[
 \operatorname{Ext}^1_{\operatorname{MT}(L)}(\mathbf{1},\mathbb Q(r))
       \otimes_{\mathbb Q}\mathbb Q_2
 \lhook\joinrel\longrightarrow H^1_{\rm cont}(G_L,\mathbb Q_2(r)),
 \qquad r=1,2 ,
\]
the kernel of the obstruction map after scalar extension is exactly the kernel of the arithmetic obstruction map. This proves the assertion by descending induction. The normalized summands of \(W\) have Tate indices only \(0,1,2\).

If the common annihilator of the translates on \(Q\) were nonzero, its first nonzero intersection with the weight filtration would embed in a pure layer. It would therefore contain an arithmetic Tate line. By the preceding paragraph, annihilation by the row is a rational linear equation on a space of maps extended from \(\mathbb Q\). A nonzero dyadic solution gives a nonzero rational solution. The inverse image in \(W\) of the image of that rational map contradicts maximality of \(K_0\). Thus the translates on the quotient span the dual after every finite extension. By the fixed line test the image of \(v\) in the quotient vanishes. Hence \(Pv\) lies in the scalar extension of the Betti realization of \(K_0\), a stable subspace killed by \(e\). This proves (B5), allowing \(K_0\) to mix several summands.

\subsection{Reduction to the open disk and the sign}

For a selected pair \((x,y)\), put \(\alpha=\xi^x,\ \beta=\xi^y,\ u=\beta/(\beta-1)\), so that \(w=u(1-\alpha)\). We claim
\[
 X(x,y)=A_xA_y-\tfrac12 A_y^2-Z_y-\operatorname{Li}_2(w).          \tag{B6}
\]
The inner partial sum is its limit plus \(O(1/n)\), which gives convergence of the series. Expanding inside the disk and taking the radial limit by Abel's theorem gives
\[
 X(x,y)=-\int_0^1
 \frac{\alpha\operatorname{Log}(1-\alpha\beta t)}{1-\alpha t}\,dt .
\]
Since \(\alpha,\beta,\alpha\beta\ne1\), the integrand is continuous on the closed interval. In the identity
\[
       1-u(1-\alpha t)=\frac{1-\alpha\beta t}{1-\beta}
\]
both numerator and denominator on the right have positive real part. Thus the principal logarithm of the quotient equals the difference of their principal logarithms, and \(u(1-\alpha t)\) avoids the dilogarithm cut. Substitution gives
\(A_xA_y+\operatorname{Li}_2(u)-\operatorname{Li}_2(w)\).
Differentiation along \(c=t\beta\) and comparison at zero give Landen's identity
\[
 \operatorname{Li}_2\big(c/(c-1)\big)
  =-\operatorname{Li}_2(c)-\tfrac12\operatorname{Log}^2(1-c).
\]
Taking \(t=1\) proves (B6). We use this identity only for complex values. The ordered cut (B3) came directly from the iterated integral.

In multiplicative classes we have \([w]=\lambda_x-\lambda_y\) and \([1-w]=\lambda_z-\lambda_y\). In the convention of V3, \S4, it follows that
\[
 [1-w]\wedge[w]=R(x,y),\qquad
 \sigma_2(w)=-[1-w]\wedge[w]=-R(x,y).                              \tag{B7}
\]
Complex conjugation leaves both classes unchanged. The minus sign of the last term in (B6) therefore gives commutator coefficient \(+R(x,y)\) for both \(X(x,y)\) and \(C(x,y)\).

\subsection{Translations in the two weights}

Let \(\theta\) be the inverse dyadic cyclotomic character on \(G_F\), and put \(H'=\ker\theta\). For \(i\in I\) write
\[
 E_i=-\tfrac12\log\big((1-\xi^i)(1-\xi^{-i})\big).
\]
Place \(-1/2\) on the de Rham column, so the Kummer translation corresponds to \(-\lambda_i\). These classes are rationally independent.

For \(u\in U\) take the two-dimensional extension of V3, Lemma 3.1 giving \(Z_u\), with comparison matrix
\(\left(\begin{smallmatrix}1&Z_u\\0&T^2\end{smallmatrix}\right)\).
By the Fourier expansion of the Bernoulli polynomial,
\[
 \frac{Z_u+Z_{-u}}2=\pi^2B_2(\{u/N\}),\qquad
 B_2(t)=t^2-t+1/6,\qquad Z_0=-T^2/24 .
\]
Passing to \(Z_u^-\) therefore only subtracts a rational multiple of \(T^2\).

To treat several conductors at once, V3, \S3 takes a common modulus divisible by four. At order two the power map on the residue quotient only needs \((\xi^u)^{N+1}=\xi^u\). Thus we can perform the calculation of V3, Proposition 3.2 at modulus \(N\) itself. A rational relation among the extension classes gives the same relation among \(\operatorname{Im}(Z_{bu}/T^2)\) for every embedding \(b\in(\mathbb Z/N)^\times\), since changing a rational lift adds a rational constant to the normalized extension parameter. For an odd character \(\chi\) induced from a primitive character \(\psi\) of conductor \(f\),
\[
 \sum_{a\in(\mathbb Z/N)^\times}\overline\chi(a)Z_a
 =\frac fN\,g(\overline\psi)
  \prod_{\substack{\ell\mid N\\\ell\nmid f}}
      (1-\ell\overline\psi(\ell))L(2,\psi).
\]
The product runs over primes. Inclusion-exclusion at the missing primes followed by summation over each class modulo \(f\) reduces the sum to the primitive Gauss sum. All factors are nonzero. Inverting one index in the imaginary-part matrix gives convolution on the odd part. Its rank is therefore \(h\). Opposite columns differ by sign, proving the independence of the \(h\) classes indexed by \(U\). We may now adjoin \(\sqrt{-1}\) and all other algebraic data required, since restriction followed by corestriction multiplies rational classes by the extension degree.

By V3, Lemma 3.3 the two families remain independent in their respective weights after dyadic realization. Restriction to \(H'\) preserves both ranks. Indeed a cocycle vanishing on \(H'\) factors through the abelian quotient \(G_F/H'\). If \(\eta\) denotes its action character, choose \(a\) with \(\eta(a)\ne1\). Comparing a cocycle \(c\) at \(ag\) and \(ga\) gives
\[
       (\eta(a)-1)c(g)=(\eta(g)-1)c(a).
\]
Thus \(c\) is a coboundary. This applies in both twists. On \(H'\) the cocycles are additive homomorphisms, so the translation vectors in each weight span the full coordinate space.

\subsection{Commutators and interpolation}

Take a linear relation over \(\overline{\mathbb Q}\) on (B2). Expand each \(C(x,y)\) by (B6) and its conjugate. For every additional \(A_x\) first express \(\lambda_x\) in the chosen basis of \(\Gamma_N\). Taking logarithms of absolute values gives the rational expansion of \(E_x\), and \(A_x-E_x\in\mathbb Q\tau\). All \(Z_y,Z_{-y}\) required in this expansion have been included in the direct sum, even for nonunit \(y\). By tensor compatibility the relation is now a single equation \(ePv=0\), to which (B5) applies.

For \(g\in H'\) we use the cohomological convention \(\ell_g([a])=-\kappa_a(g)\) on \(\Gamma_N\), where \(\kappa_a\) is the Kummer cocycle defined by compatible \(2\)-power roots of \(a\). In the markings of V3, \S4.2 and Lemma 4.1, the action on the three-dimensional object of the cube at \(w\) is
\[
 \rho_w(g)=
 \begin{pmatrix}1&a_g&c_g\\0&1&b_g\\0&0&1\end{pmatrix},
 \qquad a_g=\ell_g(-[1-w]),\qquad b_g=\ell_g([w]).
\]
Here \(a_g,b_g\) come from the two adjacent Kummer extensions. Write \([g,k]=gkg^{-1}k^{-1}\). The upper right entry of the product is \(c_g+c_k+a_gb_k\), whence
\[
 \rho_w([g,k])=1+(a_gb_k-a_kb_g)E_{02},
\]
where rows and columns start at zero and \(E_{02}\) is a matrix unit. The two original upper right entries have disappeared. The image of \(H'\) on each logarithm object and each two-dimensional extension at a root of unity is abelian. Thus the commutator acts trivially on all these objects and on the tensor products used here.

The last diagonal comparison entry of the cube is \(T^2\), with the same marking at \(w\) and \(\bar w\). Write \(b_{xy}\) for the coefficient of \(C(x,y)\). Subtract the original relation from the relation obtained by applying (B5) to the commutator. By (B6) and (B7),
\[
 0=T^2(\ell_g\wedge\ell_k)
        \left(\sum_{(x,y)\in J} b_{xy}R(x,y)\right)
 \qquad(g,k\in H').
\]
Since the \(\lambda_i\), \(i\in I\), form a basis, the rank calculation in weight one shows that the \(\ell_g\) span \((\Gamma_N\otimes\mathbb Q_2)^\vee\). Their pairwise wedges span the dual of the exterior square. The selected rational triangles remain independent after extension of scalars to the common field. Hence \(b_{xy}=0\) for every selected pair. This also removes the auxiliary terms introduced in expanding the \(C(x,y)\).

Write the two remaining translation vectors as \((u(g),v(g))\in\mathbb Q_2^m\oplus\mathbb Q_2^h\). Choose \(a\in G_F\) with \(\theta(a)\) of infinite order, using openness of the image of the cyclotomic character over a number field. Conjugation \(g\mapsto a^{-1}ga\) scales the two vectors by \(\theta(a)\) and \(\theta(a)^2\), respectively. The span of the joint image is stable under this operator and therefore under its two spectral projections. Since both coordinate projections are surjective on the span, it is the whole direct sum.

Choose \(m+h\) elements whose joint translation vectors form a basis. Ordered products of their nonnegative powers give all points of the nonnegative integer grid in that basis. On the remaining values the translations after comparison are
\[
 T\longmapsto T,\qquad
 E_i\longmapsto E_i+Tu_i,\qquad
 Z_j^-\longmapsto Z_j^-+T^2v_j.
\]
By (B5) the polynomial obtained from the relation vanishes at every grid point. Successive one-variable interpolation and the invertible change of coordinates show that it is identically zero as a polynomial in the \(u_i,v_j\). Comparing the coefficients of \(v_j\) removes all \(Z_j^-\). Comparing those of \(u_i u_j\), including \(i=j\), and then of \(u_i\) removes the \(E_iE_j\) and \(\tau E_i\), respectively. Finally \(\tau^2\ne0\). This proves independence of (B2). The counts \(1+\binom{m+1}2+r_N\) and \(m+h\) for the real and purely imaginary parts add up to (B1).

\subsection{Ranks of subfamilies and prime powers}

Let \(S\) be any set of pairs with \(x\ne0\). There are no primitivity or distinctness requirements. Under the hypotheses of Theorem~\ref{thm:numerical},
\[
\begin{aligned}
 &\dim_{\mathbb Q}\big(V_N^0+
          \langle X(x,y):(x,y)\in S\rangle_{\mathbb Q}\big)\\
 &\hspace{18mm}=\binom{s+1}{2}+h+
       \operatorname{rank}_{\mathbb Q}\{R(x,y):(x,y)\in S\}.
\end{aligned}                                                       \tag{B8}
\]
Indeed (B3) is invariant under simultaneous negation, so the reduction following the cut gives \(X(x,y)-C(x,y)\in V_N^0\). The same argument expresses every \(Z_y\) in terms of products and the selected \(Z_u^-\). Thus (B4) gives a surjection from the span of the triangles to \(V_N/V_N^0\), sending \(R(x,y)\) to the class of \(C(x,y)\). Independence of (B2) makes this an isomorphism. Restricting to the span of any subfamily gives (B8) without further comparison tests. It also proves the converse of (B4) under the same hypotheses.

Subtracting (B1) from the dimension in Theorem~\ref{thm:standard} gives \(t(N)-r_N=\delta(N)\) for the dimension of the kernel of evaluation on the standard quotient. At \(N=p^a\), with \(p\ge5\) prime and \(a\ge1\), \S7 gives
\[
       r_N=t(N)=\frac{N^2-(N/p)^2-6\varphi(N)}{12}.
\]
The evaluation surjection from the standard quotient to \(V_N\) is then an isomorphism. This proves Theorem~\ref{thm:numerical}. For the prime-power conclusion alone, independence of (B2) and the upper bound in Theorem~\ref{thm:standard} suffice.

For \(a=1\), Zhao \cite[Theorem 8.6]{Z} obtained the same conclusion under the conjecture in \cite[\S5.27(c)]{DG}. At \(a=2\) we obtain
\[
 d(2,p^2)=\mathrm{SR}(p^2)
       =\frac{5p^4-6p^3+19p^2-18p+24}{24}.
\]
Together with completeness of the standard relations this proves both assertions of \cite[Conjecture 8.7(b)]{Z} under the stated hypotheses. For instance, at level \(25\) we have \(66\) products, \(10\) odd dilogarithms and \(40\) real parts of double values. Of these \(116\) numbers, \(96\) are real and \(20\) purely imaginary.

At \(a=3\) the bound attained is \(\mathrm{SR}(p^3)\) in Corollary~\ref{cor:zhao}. For \(p>5\), \S9.1 already rules out sharpness of the printed bound \(U_{\rm Z}\) in \cite[Conjecture 8.8(b)]{Z} independently of comparison hypotheses. The two bounds coincide only at \(p=5\).

\section*{Author and AI contributions}
Jiaming Zhang directed the investigation. OpenAI's ChatGPT and Codex made substantial contributions to the mathematical arguments, the computational checks and the preparation of the manuscript.

\end{document}